\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{124B5F}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Oscillatory asymptotics for generalized Hilbert determinants beyond the spectral threshold},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cc}{\mathrm{c.c.}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\arcosh}{arcosh}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{ink}\LARGE\bfseries Oscillatory asymptotics for generalized Hilbert\\[4pt]
determinants beyond the spectral threshold\par}
\medskip
{\large Sultan Zhanakhmetov}\par
\end{center}
\begin{abstract}
For fixed $\alpha\ge 1/2$ and $\beta>1$ we study the determinant of
$I-(\beta/\pi)H_{n,\alpha}$, where $(H_{n,\alpha})_{jk}=(j+k+\alpha)^{-1}$
for $0\le j,k<n$. Set $a=\pi^{-1}\arcosh\beta$ and $N=n+(\alpha-1)/2$.
After division by $N^{a^2/2-3/8}$ the determinant is a cosine in $a\log N$
with explicit amplitude and phase, up to an additive error $O(N^{-2})$.
In particular, the term of order $1/n$ vanishes for the ordinary Hilbert matrix.
We separate a simple spectral zero from a positive factor and estimate
compressions of the reciprocal factor on a logarithmic grid. A trace
identity gives the dependence of the amplitude on the shift.
At the threshold we obtain explicit leading constants and show that a logarithmic factor occurs precisely for $\alpha>1/2$ in the stated range. Below the threshold a positive determinant calculation recovers the continued dominant coefficient. We also obtain an oscillatory law for the number of real eigenvalues
modulo four in a truncation of a Haar orthogonal matrix.
\end{abstract}


\section{Introduction and main result}
Write
\[
 H_{n,\alpha}=\left(\frac1{j+k+\alpha}\right)_{j,k=0}^{n-1},
 \qquad D_n(\alpha,\beta)=\det\left(I_n-\frac{\beta}{\pi}H_{n,\alpha}\right).
\]
For $\alpha\ge1/2$ the infinite matrix $H_\alpha/\pi$ has spectral
multiplier $\sech(\pi x)$ on $x>0$ \cite{KS}. At $\beta=1$ the symbol
$1-\beta\sech(\pi x)$ vanishes at the endpoint. For $\beta>1$ a simple
zero lies inside the support. The determinant then takes both signs,
and an asymptotic for its logarithm would lose information near its zeros.

\begin{theorem}\label{main}
Fix $\alpha\ge1/2$ and $\beta>1$. Put
\[
 a=\pi^{-1}\arcosh\beta,\quad
 \kappa=\tfrac12a^2-\tfrac38,\quad
 \sigma=\frac{\alpha-1}{2},\quad N=n+\sigma.
\]
With the constants specified below, $A_\alpha>0$ and
\begin{equation}\label{result}
 N^{-\kappa}D_n(\alpha,\beta)
 = A_\alpha\cos(a\log N+\theta_\alpha)+O_{\alpha,\beta}(N^{-2}).
\end{equation}
Equivalently, if $\phi_n=a\log n+\theta_\alpha$, then
\begin{equation}\label{correction}
 n^{-\kappa}D_n(\alpha,\beta)
 = A_\alpha\cos\phi_n+
 \frac{\sigma A_\alpha}{n}(\kappa\cos\phi_n-a\sin\phi_n)+O_{\alpha,\beta}(n^{-2}).
\end{equation}
\end{theorem}
The estimate is additive even along sequences on which the cosine tends
to zero. We make no uniformity assertion as $\beta\downarrow1$ or as
$\alpha$ grows with $n$.

\subsection{Constants}
Set $b=\alpha-1/2$. For $t>0$ define
\begin{equation}\label{v}
 v(t)=\frac1t\left(\frac{e^{-3t/2}}{1-e^{-t}}
 -\frac{2\cos(at)}{e^{2t}-1}\right),\qquad v_0=v(0)=\kappa+\tfrac12 .
\end{equation}
Extend $v$ evenly. With Euler's constant $\gamma$, put
\begin{align}
 Q_v&=\frac12\int_0^\infty t v(t)^2\dd t,\qquad
 J_b=\int_0^\infty v(t)\frac{e^{-bt}-1}{1-e^{-t}}\dd t, \label{J}\\
 L_*&=v_0(\log4+\gamma)+\int_0^\infty
 \left(\frac{v(t)}{2\sinh(t/2)}-\frac{v_0\ind_{(0,1)}(t)}t\right)\dd t
 +\frac14\log\frac{\beta-1}{4a^2}+Q_v .\label{L}
\end{align}
The identity
\[
 v(t)=\frac{e^{-t}}t\left(\frac1{2\sinh(t/2)}
             -\frac{\cos(at)}{\sinh t}\right)
\]
gives $v(t)=v_0(1-t)+O(t^2)$ at $0+$, since the expression in
parentheses is $v_0t+O(t^3)$. This and exponential decay at infinity
give absolute convergence. Define
\begin{align}
 A_{1/2}&=\frac1\pi\sqrt{\frac{2a\beta}{\tanh(\pi a)}}\,
 \exp\left(L_*+\int_0^\infty v(t)e^{-t/2}\dd t\right),\label{A}\\
 \theta_{1/2}&=a\log4-\arg\Gamma(1/2+\ii a)+\arctan(2a)
 +\int_0^\infty v(t)\sin(at)\dd t.\label{theta}
\end{align}
The entire dependence on $\alpha$ is given by
\begin{equation}\label{dependence}
 A_\alpha e^{\ii\theta_\alpha}
 = A_{1/2}e^{\ii\theta_{1/2}}e^{J_b}
 \frac{\Gamma(\alpha)\Gamma(\ii a)}{\sqrt\pi\,\Gamma(b+\ii a)} .
\end{equation}
For $b=0$ both $J_b=0$ and $\Gamma(ia)/\Gamma(b+ia)=1$. All phases are taken modulo $2\pi$.

\subsection{Relation to earlier results}
Fedele and Gebert \cite[Theorem 1.3]{FG} computed the leading logarithmic
term for a class of Hankel matrices for $|\beta|<1$. Gebert and
Poplavskyi \cite[Theorem 1.4]{GP} obtained the exponent $-3/8$ at
$(\alpha,\beta)=(1/2,1)$. Otte \cite[Theorems 1.1 and 1.2]{Otte} treated
$\beta\in\C\setminus[1,\infty)$ for $\alpha\ge1/2$ and gave a separate
threshold result with an $o(\log n)$ remainder in the logarithm.
Such a remainder can absorb a $\log\log n$ term. Theorem~\ref{criticalresult}
distinguishes the two cases and Corollary~\ref{closed} evaluates the
corank-one constant. Gebert and K\"uttler
\cite[Theorem 1.1 and Remark 1.4]{GK} consider $I\pm H_n^\delta$,
where $H_n^\delta=\pi^{-1}\sin((1+\delta)\pi) H_{n,1+\delta}$.
Thus $\alpha=1+\delta$ and $\beta=\mp\sin(\pi\alpha)$.
They obtain a bounded remainder in the logarithm away from critical
half-integers. Their new regime $\delta<-1/2$ involves edge eigenvalues.
In particular their coupled parameters satisfy $|\beta|\le1$.
For $0<\alpha<1/2$ the spectral measure in our proof would require a
discrete component \cite[Section 4.1]{KS}.

Widom \cite[Theorem 3, Eq.~(5)]{Widom} obtains two interfering terms
for a truncated Wiener--Hopf operator with two simple real zeros.
The same two-zero structure occurs here. Our finite sections are
discrete, and we compute their boundary constants using the spectral
basis of the generalized Hilbert matrix.

Section~\ref{critical} treats the threshold directly. Section~\ref{below} checks the exponent and the dominant coefficient
below the threshold. As $\beta\downarrow1$ the period $2\pi/a$ in
$\log N$ diverges and $\kappa\to-3/8$. This comparison of powers does
not justify a joint limit in $n$ and $\beta$. Our bounds also allow
the implicit constants to depend on arbitrarily large fixed $\beta$.

The linear term in \eqref{L} is related to the Pollaczek density and phase
of Freilikher, Kanzieper and Yurkevich \cite[(30), (45)--(46)]{FKY}.
The half-line quadratic correction has a counterpart in the Bessel
determinant theorem of Basor and Ehrhardt \cite[Theorem 1.1]{BE}.
The rational modification below is a rank-one instance of classical
determinant identities, for which see also \cite{Kratt}.
We derive the constants for the discrete compressions and estimate the
error by working on the complementary tail. In particular, the first
correction requires both the centering of the recurrence and a cancellation
in a scalar Schur complement.

\section{Spectral reduction}
We use the Fourier convention $\widehat u(x)=\int_\R e^{ixt}u(t)\dd t$.
Put $c=1/2$, $C=a^2+c^2$, $y=x^2$ and
\begin{equation}\label{split}
 g(x)=1-\beta\sech(\pi x),\qquad
 h(x)=g(x)\frac{x^2+c^2}{x^2-a^2},\qquad m=h^{-1},\quad f=\log h .
\end{equation}
The removable value is $h(a)=\pi C\tanh(\pi a)/(2a)$. The functions
$h,m$ are bounded above and bounded away from zero. All three functions
$h,m,f$ are smooth in $u=(x^2+c^2)^{-1}$ on $[0,4]$, by evenness at
$x=0$ and flatness of the hyperbolic secant at $u=0$.

\subsection{The spectral basis}
By Kalvoda and \v S\v tov\'i\v cek \cite[Theorem 3 and Section 4.1]{KS},
the standard vectors in $\ell^2(\mathbb N_0)$ correspond to the orthonormal
continuous dual Hahn polynomials
\[
 q_j(x^2)={}_3F_2\left(\begin{matrix}-j,1/2+\ii x,1/2-\ii x\\1,\alpha\end{matrix};1\right)
\]
for the measure $\mu_\alpha$ on $x>0$ with density
\begin{equation}\label{density}
 \frac{2x\tanh(\pi x)|\Gamma(b+\ii x)|^2}{\Gamma(\alpha)^2}
 =\frac1{2\pi|B_\alpha(x)|^2},\qquad
 B_\alpha(x)=\frac{\Gamma(\alpha)\Gamma(2\ii x)}
 {\Gamma(1/2+\ii x)^2\Gamma(b+\ii x)}.
\end{equation}
Here $H_\alpha/\pi$ acts by multiplication by $\sech(\pi x)$, with
no discrete part. We use the same symbols for functions and multiplication
operators in this basis. Let $P_n$ project onto the first $n$ coordinates
and $Q_n=I-P_n$. All compressed inverses and determinants are taken on
the indicated ranges.

Multiplication by $y+c^2$ has tridiagonal matrix $M_\alpha$ given by
\begin{equation}\label{jac}
 (M_\alpha u)_j=d_j(u_j-u_{j+1})+d_{j-1}(u_j-u_{j-1}),
 \qquad d_j=(j+1)(j+\alpha),\quad d_{-1}=0 ,
\end{equation}
as follows by substitution in the terminating series. Its bounded inverse
$R_\alpha$ has entries
\begin{equation}\label{R}
 (R_\alpha)_{jl}=\sum_{k\ge\max(j,l)}d_k^{-1},\qquad 0\le R_\alpha\le4I.
\end{equation}
Indeed, for $u=R_\alpha e_l$ summation gives
$d_j(u_j-u_{j+1})=\ind_{j\ge l}$, and $u_j\to0$.

Summing the terminating series and applying Pfaff's transformation gives
\begin{equation}\label{gen}
 \sum_{j\ge0}q_j(x^2)z^j
 =(1-z)^{-1/2+\ii x}{}_2F_1(1/2+\ii x,b+\ii x;\alpha;z).
\end{equation}
For fixed $x>0$ the connection formula at $1$ gives two singular powers
$-1/2\pm\ii x$ with analytic factors. Subtracting their leading terms
leaves an integrable boundary derivative and hence coefficients $O(j^{-1})$.
The binomial formula yields
\begin{equation}\label{darboux}
 q_j(x^2)=j^{-1/2}\left(B_\alpha(x)j^{\ii x}
 +\overline{B_\alpha(x)}j^{-\ii x}+o(1)\right).
\end{equation}
Here and below the fixed-frequency formula is locally uniform on $x>0$.

\subsection{Two exact identities}
Put $F_n=\det(P_n hP_n)>0$, $K_n=Q_n m Q_n$, $E(y)=(y+c^2)^{-1}$,
and let $\Pi_n$ be projection onto polynomials in $y$ of degree $<n$
in $L^2(h\,d\mu_\alpha)$. Write $s_j=(R_\alpha)_{j0}$.
\begin{lemma}\label{rank}
For $r_n=(I-\Pi_n)E$ we have
\begin{equation}\label{rankform}
 D_n=C F_n r_n(a^2),\qquad h r_n=Q_n K_n^{-1}Q_n s .
\end{equation}
\end{lemma}
\begin{proof}
The quotient $D_n/F_n$ is the determinant of compressed multiplication
by $1-CE$ in the weighted space, by a change of Gram basis.
The polynomial part $U$ of this multiplication is unit triangular.
The remainder on input $q$ equals $-CE(Uq)(a^2)$ since the product
vanishes at $a^2$. The rank-one determinant formula gives
$1-C(\Pi_n E)(a^2)=Cr_n(a^2)$. Finally $P_nh r_n=0$ and $Q_nr_n=Q_ns$.
Multiplying by $m$ and compressing on the tail gives the second identity.
\end{proof}

\subsection{Fourier transform of the positive factor}
The inverse transform of $f$ equals \eqref{v}. Indeed, factor
$\cosh(\pi x)-\cosh(\pi a)$ into two hyperbolic sines and cancel $x^2-a^2$.
Euler's products give factors at heights $2j$, $j\ge1$, shifted by
$\pm a$, and denominator factors at heights $j+1/2$, $j\ge0$.
For $t>0$ the inverse transform of $\log((x-u)^2+s^2)$ is
$-e^{-st-iut}/t$, by differentiation in $s$ and passage to infinity away
from $t=0$. Thus
\[
 tv(t)=\frac{e^{-t/2}}{1-e^{-t}}-e^{-ct}-\frac{2\cos(at)}{e^{2t}-1}.
\]
The product calculation is valid against compactly supported smooth tests
in $t>0$. Partial sums of logarithms of the normalized positive factors
are bounded by the corresponding full sums of at most linear growth.
The transformed series converge locally uniformly there.
Continuity at zero follows from $f\in L^1$, and $f(0)=\log((\beta-1)/(4a^2))$.

\section{The constant for the positive determinant}
We first compute the constant with an $o(1)$ error. Section~\ref{schur}
will improve the remainder by a separate argument.
\begin{theorem}\label{pos}
For the positive multiplier in \eqref{split},
\begin{equation}\label{pos0}
 \log F_n=v_0\log n+L_*+J_b+o(1).
\end{equation}
\end{theorem}

\subsection{Dependence of the trace on the shift}
\begin{lemma}\label{relative}
Let $U\in C^3[0,4]$, $U(0)=0$, and write $v_U$ for the inverse
Fourier transform of $U((x^2+c^2)^{-1})$. Then the difference below is
trace class and
\begin{equation}\label{trace}
 \Tr\big(U(R_\alpha)-U(R_{1/2})\big)
 =\int_0^\infty v_U(t)\frac{e^{-bt}-1}{1-e^{-t}}\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Each term of \eqref{R} is $d_k^{-1}w_kw_k^*$ with $w_k$ the vector
of $k+1$ initial ones followed by zeros. The series for the difference
converges in trace norm since
$\sum_{k\ge0}(k+1)|d_k(\alpha)^{-1}-d_k(1/2)^{-1}|<\infty$.
Truncating each series at $k<n$ gives operators $R_{\alpha,n}^D$
converging strongly by monotonicity and \eqref{R}. On the first $n$
coordinates this truncation is the inverse of $P_nM_\alpha P_n$, as
one sees by imposing $u_n=0$ in the difference equation.

Start with $U_s(u)=\log(1+(s^2-1/4)u)$, $0<s<1/2$. The difference
of the two functions of the truncations converges in trace norm by
expanding the logarithm and telescoping each difference of powers.
For fixed powers use strong convergence of the bounded factors and
their adjoints against trace-class operators. The majorant is geometric
with ratio $1-4s^2$. By the characteristic polynomial recurrence,
\[
 \det(I+(s^2-1/4)R_{\alpha,n}^D)=q_n(-s^2)/q_n(-1/4)=q_n(-s^2).
\]
At $x=-\ii s$ the two powers at $1$ in \eqref{gen} differ by
$2s\in(0,1)$. The leading one gives
\[
 q_n(-s^2)\sim
 \frac{\Gamma(\alpha)\Gamma(2s)}
 {\Gamma(1/2+s)^2\Gamma(b+s)}n^{s-1/2}.
\]
Taking the logarithm of the ratio gives
$\log(\Gamma(\alpha)\Gamma(s)/(\sqrt\pi\Gamma(b+s)))$.
On the right of \eqref{trace}, $v_{U_s}(t)=(e^{-t/2}-e^{-st})/t$ for $t>0$.
Differentiation gives $\psi(s)-\psi(b+s)$ by the digamma integral.
Both expressions vanish at $s=1/2$.

Both sides are continuous in the $C^3$ norm. Indeed, extend $U$ to
a compactly supported $C^3$ function with controlled norm by endpoint
Taylor polynomials and cutoffs. Its Fourier transform is bounded by
$C_1\|U\|_{C^3}(1+|t|)^{-3}$. Duhamel's formula bounds the trace norm
of the difference of the two operator exponentials by
$|t|\|R_\alpha-R_{1/2}\|_1$. On the right, the kernel is bounded and
$\|v_U\|_{L^1}\le C_2\|U\|_{C^3}$ by two integrations by parts and
$U(0)=0$. Comparing coefficients in the $C^3$-convergent expansion
of $U_s$ at $s^2-1/4=0$ proves \eqref{trace} for all positive powers
of $u$. Approximate the third derivative by polynomials and integrate
three times, preserving the initial data, to conclude.
\end{proof}

\subsection{The linear term at the reference shift}
Let $B$ denote multiplication by $f$ in the spectral basis at shift
$\alpha$. By Lemma~\ref{relative}, $\Tr P_nBP_n$ differs from its value
at $\alpha=1/2$ by $J_b+o(1)$. To compute that value, let
\[
 \sum_{m\ge0}p_m(x)z^m=(1+z^2)^{-1/2}e^{2x\arctan z},
 \qquad w(x)=\sech(\pi x).
\]
The identity $\int_\R e^{itx}w(x)\dd x=\sech(t/2)$ gives orthonormality
by integrating the product of two generating functions. Completeness
follows from exponential decay and uniqueness of the Fourier transform.
The recurrence $2xp_m=(m+1)p_{m+1}+mp_{m-1}$ identifies $(-1)^jp_{2j}$
with $q_j(x^2)$ for $\alpha=1/2$ by \eqref{jac}. The density in
\eqref{density} is then $2w$ on $x>0$. Write $b_j=\int_\R f p_{2j}^2 w\dd x$.

Integrating the product of the two series against $e^{itx}w(x)\dd x$
gives $[C_t(1-zu)-iS_t(z+u)]^{-1}$ with $C_t=\cosh(t/2)$ and
$S_t=\sinh(t/2)$. Set $u=r/z$ and extract the constant term in $z$.
The binomial series for small $r$, followed by continuation to $0<r<1$,
gives the diagonal generating function
\[
 \sum_{m\ge0}r^m\int_\R e^{itx}p_m(x)^2w(x)\dd x
 =K(r,t)=\big((1-r)^2+(1+r)^2S_t^2\big)^{-1/2}.
\]
Consequently
$\sum r^{2j}b_j=\int_0^\infty v(t)(K(r,t)+K(-r,t))\dd t$.
As $r\uparrow1$, the second kernel tends to $1/2$, contributing
$f(0)/4$. From the first integrand subtract
$v_0\ind_{(0,1)}(t)/\sqrt{(1-r)^2+t^2}$.
The remainder is bounded on $(0,1)$ uniformly near $r=1$ since
$v(t)=v_0+O(t)$ and
$K(r,t)^{-2}=(1-r)^2+t^2+O((1-r)t^2+t^4)$.
On $t\ge1$ integrability of $v$ suffices. With $\delta=-2\log r$
the subtracted integral is $v_0\log(4/\delta)+o(1)$. This proves
\[
 \sum_{j\ge0}e^{-\delta j}b_j
 =v_0\log(1/\delta)+L_*-\gamma v_0-Q_v+o(1).
\]

For clarity, the removal of smoothing does not require $b_j$ to be
positive. From $|f|\le C_1/(x^2+c^2)$ and \eqref{R} we get
$|b_j|\le C_2/(j+1)$. The measures $\sum_{j\ge1}b_j\delta_{j/n}$
have locally bounded variation on $(0,\infty)$. Every vague subsequential
limit $\nu$ satisfies
$\int(e^{-ut}-e^{-wt})\dd\nu(t)=v_0\log(w/u)$ for $u,w>0$.
The bound on $b_j$ controls both ends of these tests.
Differentiation and uniqueness of Laplace transforms give
$\dd\nu=v_0\dd t/t$. For the test $\ind_{(0,1)}(t)-e^{-t}$ the contribution
below $\eta$ is $O(\eta)$, that above $R>1$ is $O(e^{-R}/R)$, and the
variation within $\eta<1/2$ of the jump is $O(\eta+1/n)$.
The integral of the test against $\dd t/t$ is $\gamma$. Thus
\begin{equation}\label{lin}
 \Tr P_n B P_n=v_0\log n+L_*-Q_v+J_b+o(1).
\end{equation}

\subsection{The nonlinear correction}
We give details of the passage from finite sections to a half-line
convolution. Embed the sequence space isometrically in $L^2(\R)$ via
the normalized indicators of the intervals
$[\log((j+1)/(n+1)),\log((j+2)/(n+1)))$.
The range projections converge strongly to the identity by testing on
continuous functions of compact support. The projections $P_n,Q_n$
converge to the projections $P_-,P_+$ onto the negative and positive
half-lines. The embedded kernel of $R_\alpha$ is its matrix entry divided
by the square root of the product of the two interval lengths.
By \eqref{R} it tends almost everywhere to $e^{-|t-u|/2}$ and is
dominated by a constant times that function. This proves strong convergence
on compactly supported functions, hence everywhere, and Hilbert--Schmidt
convergence of the two off-diagonal blocks by square integrability on
opposite half-lines.

Both assertions carry over to $U(R_\alpha)$ for $U\in C^3[0,4]$, with
limiting Fourier multiplier $U((x^2+1/4)^{-1})$. For powers telescope
the commutator with $P_n$ and use strong convergence of both factors
and adjoints against Hilbert--Schmidt operators. For exponentials use
the series at fixed $t$ and
$\|[P_n,e^{itR_\alpha}]\|_2\le |t|\|[P_n,R_\alpha]\|_2$,
where $\|\cdot\|_2$ is the Hilbert--Schmidt norm. Then use the Fourier
extension argument in Lemma~\ref{relative}. Constant terms converge
through the range projections. Inverses of uniformly positive compressions
converge strongly on the corresponding ranges by adjoining the identity
on the complement and applying the resolvent identity.

With $P=P_n$, $Q=Q_n$, the derivative of
$\log\det(Pe^{sB}P)-s\Tr PBP$ is
\[
 \Tr\big(PBQe^{sB}P(Pe^{sB}P)^{-1}\big).
\]
The product of the off-diagonal blocks converges in trace norm.
For the remaining bounded inverse strong convergence suffices by
finite-rank approximation. The traces are uniformly bounded for
$0\le s\le1$ by the common $C^3$ bounds and positivity.
In the limit put $P=P_-$, $Q=P_+$, and let $V_\pm$ be convolution
by $v(t)\ind_{\{\pm t>0\}}$. With $A_\pm=e^{sV_\pm}$, one-sided support gives
\[
 QA_+A_-P(PA_+A_-P)^{-1}=QA_+P(PA_+^{-1}P).
\]
Let $\lambda,\eta$ be the convolution measures of $A_+,A_+^{-1}$,
including their unit atoms. In the trace the variables $x,z<0<y$
occur through $v(x-y)$ and the kernels at $u=y-z$, $t=z-x$.
Then $u,t\ge0$ and $0<y<u$, so the trace equals
$\iint v(u+t)u\dd\lambda(u)\dd\eta(t)$. The atom of $\eta$ is included
in full. The measures have finite absolute first moments by their
convolution series, justifying the integrations (or one can first
separate the identity term). Multiplication by the argument is a
derivation of convolution, hence
$(u\dd\lambda)*\dd\eta=suv(u)\ind_{u>0}\dd u$.
The limiting derivative is $2s Q_v$. Integrating on $[0,1]$ and
using \eqref{lin} proves Theorem~\ref{pos}.

\section{Centered asymptotics on the tail}
Put $X_j=j+\alpha/2$. In these coordinates
\begin{equation}\label{centers}
 d_j=(X_j+1/2)^2-\sigma^2,\qquad X_n-1/2=N .
\end{equation}
We need estimates uniform both in the tail index and over a growing
interval of frequencies. Constants in the estimates below may depend
on the two fixed parameters.

\begin{lemma}\label{waves}
For $j\ge n$ and $0<x\le2n^{1/8}$, with $n$ sufficiently large,
\begin{equation}\label{wave}
 q_j(x^2)=X_j^{-1/2}\left[B_\alpha(x)X_j^{ix}(1+E_j(x))+\cc\right],
 \quad
 |\partial_x^l E_j(x)|\le C_l X_j^{-2}(1+|x|)^5,\quad 0\le l\le5.
\end{equation}
Here $\cc$ denotes the complex conjugate of the preceding term.
The errors extend through zero with $E_j(-x)=\overline{E_j(x)}$.
\end{lemma}
\begin{proof}
Let $\mathcal L$ denote the left side of \eqref{jac} minus
$(x^2+1/4)u_j$. Fix $j$ and, for $k\ge j-1$, set
$L_k=\log(X_k/X_j)$. Use the real approximate solutions
\[
 p_k=X_k^{-1/2}\cos(xL_k),\qquad
 r_k=X_k^{-1/2}\frac{\sin(xL_k)}x
\]
with the continuous value at zero. For $u(X)=X^{-1/2}(X/X_j)^{ix}$
the differential expression $-X^2u''-2Xu'-(x^2+1/4)u$ vanishes.
Taylor expansion of the two shifts through degree three using
\eqref{centers} bounds the remaining difference by a constant times
\[
 |u''(X)|+X\sup|u'''|+X^2\sup|u^{(4)}|
\]
on $[X-1,X+1]$ at $X=X_k$. This comparison of the difference and
differential operators is independent of $x$ after cancellation of the
spectral term. Thus up to six $x$-derivatives are bounded by
$C X_k^{-5/2}(1+|x|)^4(1+L_k)^6$ for $k\ge j$.
For the odd part divided by $x$ use $g(x)/x=\int_0^1 g'(tx)\dd t$
when $g(0)=0$. This leaves five derivatives for both columns.

Write $U_k$ for the matrix with rows $(p_k,r_k),(p_{k-1},r_{k-1})$.
For the exact transfer matrix $T_k$ of the recurrence put
$I+D_k=U_{k+1}^{-1}T_kU_k$. We have
\[
 |\det U_{k+1}|=
 \frac{|\sin(x\log(1+1/X_k))|}{|x|\sqrt{X_{k+1}X_k}}
 \asymp X_k^{-2}.
\]
The sinc factor is bounded away from zero, with bounded reciprocal
derivatives in its argument. Hence the entries of $U_{k+1}^{-1}$ and
their first five derivatives are $O(X_k^{3/2}(1+L_k)^6)$.
Only the first row of $T_k U_k-U_{k+1}$ is nonzero, and equals
$(\mathcal Lp_k,\mathcal Lr_k)/d_k$. Consequently
\[
 \|\partial_x^l D_k\|
 \le C X_k^{-3}(1+|x|)^4(1+L_k)^{12},\qquad l\le5 .
\]
Summation gives $O(X_j^{-2}(1+|x|)^4)$, uniformly $O(n^{-3/2})$.
The product of inverse steps from infinity back to $j$ differs from
the identity by the same bound, including derivatives. Indeed on
$[-|x|,|x|]$ use the submultiplicative norm
$\sum_{l=0}^5\sup\|\partial^l\cdot\|/l!$, the Neumann series for each
inverse, and the exponential bound for the product. More explicitly,
denote this norm by $\|\cdot\|_*$ and put $D_k^*=(I+D_k)^{-1}-I$.
For large $n$, $\|D_k^*\|_*\le 2\|D_k\|_*$, so
\[
 \left\|\prod_{k=j}^m(I+D_k^*)-I\right\|_*
 \le \exp\left(2\sum_{k=j}^m\|D_k\|_*\right)-1 .
\]
The same bound applied to each tail proves convergence in $C^5$.
The order of the factors is increasing from left to right.

Choose limiting coordinates $(1,ix)^t$ in this basis and multiply the
solution by $X_j^{ix}$. At infinity it is $X_k^{-1/2+ix}+o(X_k^{-1/2})$
for fixed $x>0$, since the product starting at $k$ tends to the identity.
At $j$ the first row of $U_j$ gives the value
$X_j^{-1/2+ix}(1+E_j)$ with the stated bounds. The product construction
gives the conjugation symmetry also at zero. The solution and its conjugate
are independent for $x>0$. Their coefficients in $q$ are uniquely fixed
by \eqref{darboux}, since $x\log k$ visits every arc modulo $2\pi$
infinitely often. This proves the lemma.
\end{proof}

\subsection{The kernel of the reciprocal factor}
Let $k$ be the inverse Fourier transform of $m-1$. We split
\begin{equation}\label{W}
 m(x)-1=-\frac{C}{x^2+c^2}+W(x),\qquad
 W(x)=\frac{(x^2-a^2)\beta}{(x^2+c^2)(\cosh(\pi x)-\beta)} .
\end{equation}
The singularities of $W$ at $\pm a$ are removable.
Its derivatives decay exponentially on the real line. By shifting the
contour for $W$ and transforming the rational term explicitly, $k$ is
continuous, even and smooth on each closed half-line with one-sided
derivatives. Each of these derivatives, including order zero, is
$O(e^{-\eta|t|})$ for any $0<\eta<1/2$.

For $j\ge n$ set
\[
 t_j=\log(X_j/N),\qquad \omega_j=1/X_j,\qquad w_j=1+t_j,\qquad
 \|u\|_w=\|wu\|_{\ell^2}.
\]
Here $w_j$ denotes a sequence weight, unrelated to the reference
density $w(x)$. Define the error matrix by
\begin{equation}\label{matrix}
 (K_n)_{jl}=\delta_{jl}+\sqrt{\omega_j\omega_l}\,k(t_j-t_l)+\mathcal E_{jl}.
\end{equation}
\begin{lemma}\label{tail}
The matrix $\mathcal E$ has operator norm $O(N^{-2})$ in both the
ordinary and weighted spaces. Moreover
\begin{equation}\label{column}
 |\mathcal E_{nn}|\le C_1\omega_n N^{-2},\qquad
 \|\mathcal E e_n\|_w\le C_1\sqrt{\omega_n}N^{-2}.
\end{equation}
\end{lemma}
\begin{proof}
For $l\ge j$ formula \eqref{R} gives
$(R_\alpha)_{jl}=X_l^{-1}+O(X_l^{-3})$.
Indeed $d_k^{-1}=(X_k+1/2)^{-2}+O(X_k^{-4})$ and the midpoint
rule applies on $[X_l,\infty)$. The leading term equals
$\sqrt{\omega_j\omega_l}e^{-|t_j-t_l|/2}$, as required by \eqref{W}.

For $W$ use a smooth even cutoff $\chi(x/n^{1/8})$ equal to one
for $|x|\le n^{1/8}$ and zero for $|x|\ge2n^{1/8}$.
The omitted operator is $O(N^{-p})$ for every fixed $p$ in both norms.
For the weighted assertion put $X=\operatorname{diag}(\log X_j)$ on
the full sequence space. The commutator $[X,R_\alpha]$ is bounded by
Schur's test with weights $X_j^{-1/2}$. Indeed, on the block where
the ratio of the larger $X_j,X_l$ to the smaller lies between $2^d$
and $2^{d+1}$ the normalized row sum is $O((1+d)2^{-d/2})$
by \eqref{R}. The bound holds also for $X$ truncated above.
Duhamel's formula as in Lemma~\ref{relative} gives
$\|[X,U(R_\alpha)]\|\le C_2\|U\|_{C^3[0,4]}$.
For the omitted part, written as a function of $(x^2+c^2)^{-1}$,
this last norm is smaller than any power of $N^{-1}$ since the
chain rule costs only polynomial factors against exponential decay.
Subtracting a scalar from $X$ does not change its commutator. Compressing
to the tail and using $w_j\ge1$ proves the claim, first with a truncated
weight and then by passage to the limit. It also gives \eqref{column}
for this part since $w_n=O(1)$.

In the remaining integral use \eqref{density} and Lemma~\ref{waves}.
After division by $\sqrt{\omega_j\omega_l}$ and even extension, the two
integrands against $W\chi\dd x/(2\pi)$ on $\R$ are
\begin{align*}
 &e^{ix\log(X_j/X_l)}(1+E_j(x))(1+\overline{E_l(x)}),\\
 &e^{ix\log(X_jX_l)}\frac{B_\alpha(x)}{B_\alpha(-x)}
 (1+E_j(x))(1+E_l(x)).
\end{align*}
The gamma quotient is smooth at zero after removal of its singularity.
Its derivatives have at most polynomial growth on the real line by
Stirling's formula. Terms with at least one error factor contribute
$O(N^{-2}(1+|t_j-t_l|)^{-5})$ by the direct bound and five integrations
by parts. Here one retains the polynomial frequency bounds in
\eqref{wave} under the exponentially decaying integral. For the second
phase use $\log(X_jX_l)\ge|t_j-t_l|$ for large $n$. Removing the
cutoff in the two leading terms costs an error of the same size.

The first leading integral is the desired transform of $W$. In the
reflected integral move the contour to $\Im x=5/4$.
At $x=i/2$ the pole of $W$ is canceled by a zero of
$B_\alpha(x)/B_\alpha(-x)$. Indeed the simple pole of $\Gamma(2ix)$
is divided by the double pole of $\Gamma(1/2+ix)^2$, and
$1/\Gamma(b+ix)$ can only increase the vanishing order.
At $x=i$ there is at most a simple pole. There are no other poles
in the strip, as is seen from \eqref{density} and \eqref{W}.
On the shifted line the quotient has at most polynomial growth and
$W$ decays exponentially. The residue and shifted integral are
$O((X_jX_l)^{-1})$. Since $X_jX_l=N^2e^{t_j+t_l}$ this suffices.
In particular the reflected part introduces no term of order $N^{-1}$.

Up to the negligible operator already estimated, we have proved
\[
 |\mathcal E_{jl}|\le C_3N^{-2}\sqrt{\omega_j\omega_l}
 (1+|t_j-t_l|)^{-5}.
\]
Conjugation by $w$ costs a factor at most $1+|t_j-t_l|$.
Schur's test with weights $\sqrt{\omega_j}$ now applies since
$\sup_j\sum_l\omega_l(1+|t_j-t_l|)^{-p}<\infty$ for $p>1$ by
comparison with the integral on the logarithmic cells. In detail, a cell
has length comparable to $\omega_l$ and diameter at most $2/N$.
Replacing $t_l$ by any point of that cell changes the summand's
decay factor by at most a fixed factor. After conjugation, the row
and column bounds therefore reduce to
$\int_{\mathbb R}(1+|s|)^{-4}\dd s$. For column $n$ the squared
weighted norm is bounded by a constant times
$N^{-4}\omega_n\sum_j\omega_j(1+t_j)^{-8}=O(N^{-4}\omega_n)$.
The diagonal bound follows directly, proving \eqref{column}.
\end{proof}

\section{Half-line inversion and the first correction}\label{schur}
Let $K$ be the compression to $[0,\infty)$ of convolution by $\delta_0+k$.
For a continuous function $u$ put $(S_Nu)_j=\sqrt{\omega_j}u(t_j)$,
$j\ge n$. We say that $u$ has exponential bounds if it is $C^2$ on
the closed half-line and $|u^{(l)}(t)|\le C_1 e^{-\eta t}$ for
$0\le l\le2$ and some $\eta>0$, with right derivatives at zero.

\begin{lemma}\label{inverse}
For functions $u$ with exponential bounds,
\begin{equation}\label{quad}
 \|K_n S_Nu-S_N Ku\|_w=O(N^{-2}),\qquad
 \|K_n^{-1} S_Nu-S_N K^{-1}u\|_w=O(N^{-2}).
\end{equation}
The estimates are uniform for common exponential bounds.
\end{lemma}
\begin{proof}
The logarithmic cells with endpoints $\log((X_l\pm1/2)/N)$ partition
the half-line. Their lengths are $\omega_l+O(\omega_l^3)$ and their
centers differ from $t_l$ by $O(\omega_l^2)$. For the integrand
$k(t_j-z)u(z)$ the quadrature error on cell $l\ne j$ is at most
$C_2\omega_l^3 e^{-\eta' (t_l+|t_j-t_l|)}$ for
$0<\eta'<\min(\eta,1/2)$. On the single cell $l=j$ Lipschitz continuity
gives $C_2\omega_j^2e^{-\eta't_j}$. The sum is
$O(N^{-2}e^{-\eta't_j/2})$ before multiplication by $\sqrt{\omega_j}$.
The first assertion follows from Lemma~\ref{tail}. The same quadrature
without the corner gives
\begin{equation}\label{pairing}
 \langle S_Nu,S_Nv_1\rangle=\langle u,v_1\rangle+O(N^{-2})
\end{equation}
for two functions with exponential bounds.

Both $K$ and $K_n$ have a common strictly positive lower bound.
The inverse $K_n^{-1}$ is uniformly bounded in the weighted space
as well, by the commutator estimate in the proof of Lemma~\ref{tail}
applied to $m$ and the identity
$[X,K_n^{-1}]=-K_n^{-1}[X,K_n]K_n^{-1}$ on the tail.
One can first truncate the weight and then use Fatou's lemma.

For $z=K^{-1}u$ the exponential bounds persist, possibly with a smaller
exponent. In fact, conjugation of $K$ by multiplication by
$e^{\delta\min(t,L)}$ changes it in norm by at most
$\int_\R |k(t)|(e^{\delta|t|}-1)\dd t=o(1)$ as $\delta\downarrow0$,
uniformly in $L$. Choose $\delta<\min(\eta,1/2)$ so that the norm change is less
than half the lower bound of $K$. Writing $W_L=e^{\delta\min(t,L)}$
gives $\|W_Lz\|_2\le 2\|K^{-1}\|\|e^{\delta t}u\|_2$.
Monotone convergence yields $e^{\delta t}z\in L^2$.
For the ordinary derivatives $k^{(j)}$ off zero, $0\le j\le2$,
\[
 e^{\delta t}|(k^{(j)}*z)(t)|
 \le \|e^{\delta|\cdot|}k^{(j)}\|_2\,\|e^{\delta\cdot}z\|_2 .
\]
These convolutions are continuous by continuity of translation in $L^2$.
The equation $z=u-k*z$, with zero extension in the convolution, now
gives exponential pointwise bounds by Cauchy--Schwarz. Differentiating
once and twice gives the derivative bounds. In the second derivative
the jump of $k'$ contributes a multiple of $z(t)$, and at zero we
take right limits. Applying the first estimate to $z$ and multiplying
by $K_n^{-1}$ proves the second.
\end{proof}

\subsection{A scalar Schur complement}
Write $\ell=\log((N+1)/N)$ and $z=Q_{n+1}m e_n$.
Since $K_n^{-1}$ is the Schur complement of $P_n hP_n$ in $h$,
two block eliminations give
\begin{equation}\label{pivot}
 \frac{F_{n+1}}{F_n}=(K_n^{-1})_{nn}
 =\big[(K_n)_{nn}-\langle z,K_{n+1}^{-1}z\rangle\big]^{-1}.
\end{equation}
Put $k_d(t)=k(t+d)$ for $t\ge0$, where
$d=\log((N+1)/X_n)=\ell/2+O(N^{-2})$. The new left endpoint for
the remaining tail is $N+1$. By \eqref{column},
\[
 (K_n)_{nn}=1+\omega_n k(0)+O(N^{-3}),\qquad
 z=\sqrt{\omega_n}\left[S_{N+1}k_d+O_{\ell^2}(N^{-2})\right].
\]
As $\omega_n=\ell+O(N^{-3})$, Lemma~\ref{inverse} and \eqref{pairing} imply
\begin{equation}\label{ratio}
 \frac{F_n}{F_{n+1}}=
 1+\ell\big[k(0)-\langle k_d,K^{-1}k_d\rangle\big]+O(N^{-3}).
\end{equation}
The bounds used here are uniform in $0\le d\le1$.

Set $p=K^{-1}k_0$ and $r=p(0)$. Evaluation of $Kp=k_0$ at zero
gives $k(0)-\langle k_0,p\rangle=r$. Differentiate the same equation
in its output variable and pair with $p$. Since $k'$ is odd,
\[
 \langle k'_0,p\rangle=\int_0^\infty p'(t)p(t)\dd t+
 \iint_{(0,\infty)^2}k'(t-u)p(u)p(t)\dd u\dd t=-\frac{r^2}{2}.
\]
All integrals converge absolutely by the preceding lemma.
Using $k_d=k_0+dk'_0+O_{L^2}(d^2)$ and self-adjointness in
\eqref{ratio} gives
\[
 \frac{F_n}{F_{n+1}}=1+r\ell+\frac{r^2\ell^2}{2}+O(N^{-3}),
 \qquad
 \log F_{n+1}-\log F_n=-r\ell+O(N^{-3}).
\]
Thus the quadratic term cancels in the logarithm. The sequence
$\log F_n+r\log N$ has a finite limit with error $O(N^{-2})$
by summation from $n$ to infinity. Comparing with \eqref{pos0} gives
$-r=v_0$ and
\begin{equation}\label{positive}
 F_n=N^{v_0}e^{L_*+J_b}(1+O(N^{-2})).
\end{equation}

\subsection{Evaluation at the spectral zero}
Let $u(t)=e^{-ct}$ for $t\ge0$ and $z_0=K^{-1}u$.
By \eqref{R} and the centered midpoint estimate in Lemma~\ref{tail},
$s_j=X_j^{-1}+O(X_j^{-3})$. Consequently
\[
 N^{1/2}Q_n s=S_Nu+O_w(N^{-2}),\qquad
 N^{1/2}K_n^{-1}Q_n s=S_Nz_0+O_w(N^{-2}).
\]
The first estimate follows by summing the squared remainders with
weight $(1+t_j)^2$. The second follows from Lemma~\ref{inverse}.
Evaluation at $a$ is uniformly bounded on this weighted tail since
\[
 \sum_{j\ge n}\frac{|q_j(a^2)|^2}{(1+t_j)^2}
 \le C_a\sum_{j\ge n}\frac{\omega_j}{(1+t_j)^2}=O(1).
\]
The same estimate locally uniformly on $a>0$ shows that the series
in \eqref{rankform} represents $h r_n$ pointwise, by completeness
and the positive spectral density. Applying \eqref{wave} and the
midpoint rule to $z_0(t)e^{iat}$, whose derivatives have exponential
bounds, yields
\begin{equation}\label{end}
 N^{1/2}r_n(a^2)=
 \frac{1}{h(a)}\left[B_\alpha(a)N^{ia}\widehat z_0(a)+\cc\right]+O(N^{-2}).
\end{equation}
Here $z_0$ is extended by zero to the negative axis. The error from
\eqref{wave} is bounded by $C_a\sum_{j\ge n}\omega_j X_j^{-2}|z_0(t_j)|$.

To evaluate the transform, define
\[
 h_\pm(x)=\exp\left(\int_{\pm t>0}v(t)e^{ixt}\dd t\right).
\]
The corresponding convolution kernels and those of their inverses are
supported on the indicated half-lines by the convolution exponential
series. They include a unit atom. On the real axis $h=h_+h_-$.
If $P_+$ denotes restriction followed by zero extension, then on its
range $K$ factors as the compression of $1/h_-$ times the compression of
$1/h_+$. This follows because $1/h_+$ preserves the positive half-line.
Each compressed factor is inverted by compressing its reciprocal,
by one-sided support. Thus $K^{-1}$ applies first the compressed
multiplier $h_-$ and then $h_+$. The first sends $u$ to
$h_-(-ic)u$, since its kernel is supported on the negative half-line.
It follows that
\[
 \widehat z_0(a)=\frac{h_-(-ic)h_+(a)}{c-ia}.
\]
Combining \eqref{rankform}, \eqref{positive} and \eqref{end} proves
\eqref{result} with
\[
 A_\alpha e^{i\theta_\alpha}
 =\frac{2C e^{L_*+J_b} B_\alpha(a)h_-(-ic)}{(c-ia)h_-(a)}.
\]
Indeed $v_0-c=\kappa$. The duplication formula gives
$B_{1/2}(a)=4^{ia}/(2\Gamma(1/2+ia))$ and
$B_\alpha(a)/B_{1/2}(a)=\Gamma(\alpha)\Gamma(ia)/
(\sqrt\pi\Gamma(b+ia))$. Using $|h_-(a)|=\sqrt{h(a)}$ and
$|\Gamma(1/2+ia)|^2=\pi/\beta$ gives \eqref{A}--\eqref{dependence}.
Taylor expansion in $\sigma/n$ proves \eqref{correction}.
This completes the proof of Theorem~\ref{main}.\hfill$\square$

\section{A check below the threshold}\label{below}
For $-1<\beta<1$ put $d=\arccos(\beta)/\pi\in(0,1)$, $a=-id$,
and $C=c^2-d^2$. Retain the definitions of $h,v,L_*,J_b,h_\pm$
with this value of $a$. Then $h>0$, and the logarithm in \eqref{L}
has positive argument. The Fourier formula \eqref{v} continues to hold
by the same product calculation, now with heights $2j\pm d$.
In particular $v$ still decays exponentially. Define
\[
 \mathcal C_\alpha(a)=
 \frac{C e^{L_*+J_b}B_\alpha(a)h_-(-ic)}
 {(c-ia)h_-(a)} .
\]
In this expression cancel $C/(c-ia)=c+ia$ before evaluating
at $a=-ic$. For $d=c$ the original determinant and the resulting
coefficient are both one, since $v=0$ and $B_\alpha(-ic)=1$.
For real $a>0$ this is the coefficient of $N^{ia}$ in the normalized
oscillation, namely $A_\alpha e^{i\theta_\alpha}/2$.
This expression has a meromorphic continuation through a neighborhood
of the segment from $0$ to $-id$, with a possible pole at zero.
In fact the quotient inside the logarithm in \eqref{L} has a removable
nonzero limit there, and the integrals converge locally uniformly
by exponential decay and the expansion at $t=0$.

\begin{theorem}
For fixed $\alpha\ge1/2$ and $-1<\beta<1$,
\[
 D_n(\alpha,\beta)=\mathcal C_\alpha(-id)\,
 N^{1/8-d^2/2+d-c}(1+o(1)),\qquad
 1/8-d^2/2+d-c=
 -\frac{\arcsin\beta}{2\pi}-\frac{(\arcsin\beta)^2}{2\pi^2}.
\]
\end{theorem}
\begin{proof}
Write $g(x)=h(x)(x^2+d^2)/(x^2+c^2)$.
The inverse transform of $\log g$ is $v+u$, with
$u(t)=(e^{-ct}-e^{-dt})/t$ for $t>0$, extended evenly.
The proof of Theorem~\ref{pos} applies directly to $g$.
Indeed $\log g$ is a smooth function of $(x^2+c^2)^{-1}$ vanishing
at zero in that variable, and $v+u$ is exponentially decreasing and
Lipschitz at zero. These give the trace comparison, the bound on the
diagonal entries used to remove smoothing, and the finite first
moments in the convolution argument. Thus the log coefficient is
$v_0+u(0)=1/8-d^2/2+d-c$. The constant is given by \eqref{L}
and \eqref{J} with $v$ replaced by $v+u$ and $f(0)$ by $\log g(0)$.

To compute the change in this constant, the part linear in $u$
from the regularized integral and its counterterm is
\[
 (d-c)(\log4+\gamma)+\int_0^\infty
 \left(\frac{u(t)}{2\sinh(t/2)}
 -\frac{(d-c)\ind_{(0,1)}(t)}t\right)\dd t
 =(d-c)\log4-\log\Gamma(c+d).
\]
Both sides vanish at $d=c$. Differentiation gives
$\log4-\psi(c+d)$ by the digamma integral and
$\int_0^\infty(\ind_{(0,1)}(t)-e^{-t})\dd t/t=\gamma$.
The change from the value at zero is $\tfrac12\log(d/c)$.
Frullani's integral and the gamma integral give
\[
 Q_u=\frac12\log\frac{(c+d)^2}{4cd},\qquad
 J_b(u)=\log\frac{\Gamma(\alpha)\Gamma(d)}
 {\sqrt\pi\,\Gamma(b+d)}.
\]
For the latter identity one can differentiate in $d$ to obtain
$\psi(d)-\psi(b+d)$ and use the value zero at $d=c$.
Finally the cross term in $Q_{v+u}$ is
\[
 \int_0^\infty t v(t)u(t)\dd t
 =\log\frac{h_-(-ic)}{h_-(-id)}.
\]
Exponentiating, the combined factor multiplying $e^{L_*+J_b}$ is
\[
 \frac{4^{d-c}(c+d)}{2c\,\Gamma(c+d)}
 \frac{\Gamma(\alpha)\Gamma(d)}{\sqrt\pi\,\Gamma(b+d)}
 \frac{h_-(-ic)}{h_-(-id)} .
\]
Since $2c=1$, $C/(c-d)=c+d$ and
$B_{1/2}(-id)=4^d/(2\Gamma(c+d))$, this gives exactly the claimed
coefficient. Replacing $n$ by $N$ preserves the relative $o(1)$.
\end{proof}
This verifies the dominant coefficient by a positive determinant
calculation. The exponent agrees with \cite{FG,Otte}. The formal ratio of the two powers $N^{-d}$ and $N^d$ is
$N^{-2d}$, which decays slowly for small $d$. The positive
determinant argument gives no two-term error estimate here. The bounded
remainder in \cite[Theorem 1.1]{Otte} for the logarithm does not
specify this constant. The argument above does not continue the
error estimate of Theorem~\ref{main} through $\beta=1$.

\section{The spectral threshold}\label{critical}
We now fix $\beta=1$. All limits in this section are taken at fixed
$\alpha$. The proof uses the zero-frequency polynomial directly.

Set $c=1/2$, $b=\alpha-c$ and evaluate $L_*,J_b$ at $a=0$ using
$\lim_{a\to0}(\cosh(\pi a)-1)/(4a^2)=\pi^2/8$. Put
\[
 v(t)=\frac{2e^{-t}\sinh^2(t/4)}{t\sinh t},\qquad
 T_b=\frac{c}{\sqrt{\pi^2/8}}\exp\left(
 L_*+J_b+\int_0^\infty e^{-ct}v(t)\dd t\right).
\]
The quantities $T_b$ are finite and strictly positive.
Write $\psi=\Gamma'/\Gamma$.

\begin{theorem}\label{criticalresult}
With $N=n+(\alpha-1)/2$ one has
\begin{align}
 N^{3/8}D_n(1/2,1)&=\frac{T_0}{\sqrt\pi}+O(N^{-2}),\label{halfcrit}\\
 N^{3/8}D_n(\alpha,1)&=
 T_b\frac{\Gamma(\alpha)}{\pi\Gamma(b)}
 \left(\log N+7\log2-\psi(b)\right)
 +O_\alpha(N^{-2}\log N),\qquad \alpha>1/2 .\label{gencrit}
\end{align}
In particular the relative error in both leading expressions, retaining
the additive constant inside the parentheses, is $O_\alpha(N^{-2})$.
\end{theorem}

\subsection{The positive factor and a stronger weight}
At the threshold the exact factorization is
\[
 g(x)=1-\sech(\pi x)=h(x)\frac{x^2}{x^2+c^2},\qquad
 h(0)=\pi^2/8,\qquad C=c^2.
\]
Thus $h$ extends to a smooth strictly positive function bounded away
from zero. The identities \eqref{rankform} hold with evaluation at
$y=0$, since their polynomial proof allows $a=0$. The proofs of
Sections 3--5 up to and including \eqref{positive} still apply.
Specifically the two sequences of heights $2j$ in the Fourier
calculation now coincide, giving the displayed $v$. In \eqref{W}
the quotient $x^2/(\cosh(\pi x)-1)$ is regular at zero and the
next nonzero imaginary poles have height two. The cancellation at
$i/2$ and the contour bound are unchanged. The wave estimate
\eqref{wave} is independent of $\beta$. Consequently
\[
 F_n=N^{1/8}e^{L_*+J_b}(1+O(N^{-2})).
\]

Evaluation at zero requires additional control. Use the norm
$\|u\|_{w^2}=\|(1+t_j)^2u_j\|_{\ell^2}$. We claim that
\begin{equation}\label{criticalvector}
 N^{1/2}K_n^{-1}Q_ns=S_Nz_0+O_{w^2}(N^{-2}),\qquad
 z_0=K^{-1}(e^{-ct}).
\end{equation}
Here $K$ and $K_n$ refer to the present $m=1/h$.
We detail the changes needed in Lemmas~\ref{tail} and \ref{inverse}.
For the pointwise remainder in Lemma~\ref{tail}, conjugation by $w^2$
leaves decay $(1+|t_j-t_l|)^{-3}$, still summable against the grid
weights. The quadrature bounds decay exponentially, so their weighted
norms have the same order.

For the discarded high frequencies and the inverse bound use the
truncated diagonal $X=\operatorname{diag}(\min(\log X_j,L))$ and
$\mathrm{ad}_X A=[X,A]$. For $r=1,2$, the dyadic Schur argument of
Lemma~\ref{tail} bounds $\|\mathrm{ad}_X^r R_\alpha\|$ uniformly in
$L$, since $\sum_{k\ge0}(1+k)^r2^{-k/2}<\infty$. Applying Duhamel's
formula twice bounds the first and second commutators of
$e^{isR_\alpha}$ by $C_1(|s|+s^2)$. A compactly supported $C^4$
extension and Fourier inversion hence bound both commutators of
$U(R_\alpha)$ by $C_2\|U\|_{C^4[0,4]}$. The omitted symbol in
Lemma~\ref{tail} has this norm smaller than every power of $N^{-1}$,
by the same chain rule argument. Compression commutes with the
diagonal. For $A=K_n$ the inverse identity for the first commutator
and
\[
 \mathrm{ad}_X^2(A^{-1})=
 2A^{-1}[X,A]A^{-1}[X,A]A^{-1}
 -A^{-1}(\mathrm{ad}_X^2 A)A^{-1}
\]
give uniform bounds by strict positivity. On the tail put
$W=X+(1-\log N)I$ with $L\ge\log N$. Then $W\ge I$ and
$W^2A=AW^2+2[X,A]W+\mathrm{ad}_X^2 A$ for every bounded $A$.
Passing to the limit proves the required weighted estimates.
Finally the approximation $N^{1/2}Q_ns=S_N(e^{-ct})+O_{w^2}(N^{-2})$
follows from $s_j=X_j^{-1}+O(X_j^{-3})$ by summation. Applying
the weighted version of \eqref{quad} proves \eqref{criticalvector}.

\subsection{Coalescence of the two solutions}
For $b>0$ expansion of the gamma factors gives
\[
 B_\alpha(x)=\frac{\Gamma(\alpha)}{\pi\Gamma(b)}
 \left(\frac1{2ix}+2\log2-\frac12\psi(b)+O(x)\right).
\]
Here $-\gamma-\psi(1/2)=2\log2$. For $b=0$ the duplication formula
instead gives $B_{1/2}(0)=1/(2\sqrt\pi)$. In \eqref{wave} the terms
with poles cancel, since $E_j(0)$ is real. The derivative bound on
$E_j$ controls the finite part of the product with the pole. We obtain
\[
 X_j^{1/2}q_j(0)=
 \begin{cases}
 1/\sqrt\pi+O(X_j^{-2}), & b=0,\\
 \dfrac{\Gamma(\alpha)}{\pi\Gamma(b)}
 (\log X_j+4\log2-\psi(b))+O_\alpha(X_j^{-2}(1+\log X_j)),& b>0 .
 \end{cases}
\]
For small real $x$ the difference quotient in the pole term is
bounded using $|\sin(x\log X_j)|\le |x|\log X_j$ and the first
derivative of $E_j$. Hence the same upper bound
$O_\alpha(X_j^{-1/2}(1+\log X_j))$ holds uniformly near zero,
with the logarithm omitted if $b=0$. In particular
\[
 \left(\sum_{j\ge n}|q_j(x^2)|^2(1+t_j)^{-4}\right)^{1/2}
 =\begin{cases}O(1),& b=0,\\ O_\alpha(1+\log N),&b>0.\end{cases}
\]
The spectral series in \eqref{rankform} thus converges uniformly near
zero by Cauchy--Schwarz and \eqref{criticalvector}. Its continuous
sum agrees with $hr_n$ almost everywhere, hence also at the endpoint.

\begin{proof}[Proof of Theorem~\ref{criticalresult}]
Put $Z_j=\int_0^\infty t^j z_0(t)\dd t$ for $j=0,1$.
By \eqref{criticalvector}, writing $\log X_j=\log N+t_j$ and applying
midpoint quadrature to $z_0$ and $t z_0$, we have
\[
 N^{1/2}h(0)r_n(0)=
 \begin{cases}
 Z_0/\sqrt\pi+O(N^{-2}),& b=0,\\
 \dfrac{\Gamma(\alpha)}{\pi\Gamma(b)}
 \big[(\log N+4\log2-\psi(b))Z_0+Z_1\big]
 +O_\alpha(N^{-2}\log N),& b>0 .
 \end{cases}
\]
The quadrature errors are $O(N^{-2})$ before multiplication by the
displayed coefficients, since $z_0$ and its first two derivatives
decay exponentially. The polynomial remainders obey the same bounds
after summation against $\omega_j|z_0(t_j)|$.

The half-line factorization in Section 5 gives, for real $\xi$,
$\widehat z_0(\xi)=h_-(-ic)h_+(\xi)/(c-i\xi)$. Therefore
\[
 Z_0=h_-(-ic)\sqrt{h(0)}/c,\qquad
 \frac{Z_1}{Z_0}=\frac1c+\int_0^\infty t v(t)\dd t=3\log2 .
\]
For the last equality integrate \eqref{v} with $a=0$ from $\epsilon$
to infinity after multiplication by $t$. The two integrals are
$2\operatorname{arctanh}(e^{-\epsilon/2})-2e^{-\epsilon/2}$
and $-\log(1-e^{-2\epsilon})$. Their difference tends to
$3\log2-2$. Substituting these moments and $D_n=c^2F_nr_n(0)$
proves both formulas.
\end{proof}

The pole in the continued coefficient of Section~\ref{below} is thus
simple for $b>0$ and removable for $b=0$. The endpoint proof does not
take a limit in the oscillatory error term. No uniform estimate for
a simultaneous approach to the threshold is asserted.

\subsection{The constant for a corank-one truncation}\label{comparison}
Let $C_0=T_0/\sqrt\pi$. By \cite[(1.6)--(1.8)]{GP}, $D_n(1/2,1)$
is the probability that the upper left $2n\times 2n$ block of a Haar
orthogonal matrix of order $2n+1$ has no real eigenvalues.
In particular $C_0$ uses the half-size $n$. Using the full block size
$2n$ would multiply the leading coefficient by $2^{3/8}$.

Gebert and Poplavskyi \cite[Theorem 1.4, Eqs.~(1.12)--(1.14)]{GP}
prove $\log D_n(1/2,1)=-\tfrac38\log n+o(\log n)$.
Their upper and lower bounds in Section~3 concern the ratio of these
logarithms. Poplavskyi and Schehr \cite[Eqs.~(18)--(19)]{PS} obtain
the exponent from the generating function, with an $o(1)$ in the
power of $n$ in (18). Neither estimate determines a multiplicative
constant. By \eqref{halfcrit} we have the more precise relation
\[
 \log D_n(1/2,1)=-\tfrac38\log(n-1/4)+\log C_0+O(n^{-2}).
\]

\begin{corollary}\label{closed}
With $\zeta$ denoting the Riemann zeta function,
\[
 C_0=\frac{2^{3/4}\pi^{3/2}\exp(\tfrac92\zeta'(-1))}
 {\Gamma(1/4)^2}=0.3384141012173800094\ldots .
\]
\end{corollary}
\begin{proof}
For $t>0$ set
\[
 A=(2\sinh(t/2))^{-1},\qquad B=2/(e^{2t}-1),\qquad z=e^{-t/2},
 \qquad P=tv(t)=A-z-B.
\]
The integrand in the formula for $\log C_0$, apart from the
counterterm and the factor $1/t$, is
\[
 F=(A+z)P+\tfrac12 P^2
 =\tfrac32 A^2-Az-\tfrac12z^2-2AB+\tfrac12 B^2 .
\]
Thus $F(0)=1/8$ by continuity. Define
$M(s)=\Gamma(s)^{-1}\int_0^\infty t^{s-1}F(t)\dd t$ for $\Re s>0$.
Subtracting $\ind_{(0,1)}(t)/8$ under the integral and restoring
$1/(8s)$ before division by $\Gamma(s)$ yields
\[
 M'(0)=\gamma/8+\int_0^\infty
 (F(t)-\ind_{(0,1)}(t)/8)\frac{\dd t}{t}.
\]
The remaining terms in $\log C_0$ sum to
$\tfrac18\log4-\tfrac14\log(\pi^2/8)-\log(2\sqrt\pi)=-\log\pi$.

For $\Re s>2$ expand all factors in exponentials. Write $\zeta(s,x)$
for the Hurwitz zeta function. The contribution of $AB$ alone is
\[
 U(s)=(2^{s-1}-1)\zeta(s-1)
 -2^{-s-1}\big(\zeta(s,1/4)+3\zeta(s,3/4)\big).
\]
In fact the coefficient of $e^{-(m+1/2)t}$ in $AB$ is
$2\lfloor m/2\rfloor$, and splitting by parity gives $U$.
The other products are geometric series or their derivatives, giving
\[
 M(s)=\tfrac32\zeta(s-1)-\zeta(s)-\tfrac12-2U(s)
       +2^{1-s}\big(\zeta(s-1)-\zeta(s)\big).
\]
Continue to zero and use $\zeta(0,x)=1/2-x$,
$\zeta'(0,x)=\log\Gamma(x)-\tfrac12\log(2\pi)$,
$\zeta(-1)=-1/12$ and $\Gamma(1/4)\Gamma(3/4)=\pi\sqrt2$. This gives
\[
 M'(0)=\tfrac92\zeta'(-1)+\tfrac34\log2+
 \tfrac52\log\pi-2\log\Gamma(1/4).
\]
Subtracting $\log\pi$ proves the formula.
\end{proof}

\subsection{Comparison with the continuous gap probability}
The relation to diffusion, real zeros of random polynomials and truncated
orthogonal matrices is developed in \cite{PS,GP,Dornic}.
It is important to specify both the process and the interval.
For the Gaussian power series with independent standard real normal
coefficients, let $P(u,v)$ denote the probability of no real zeros
in $(u,v)\subset(-1,1)$. Write $L=\operatorname{arctanh}v-
\operatorname{arctanh}u$. By FitzGerald, Tribe and Zaboronski
\cite[Eq.~(17) and Corollary 6, Eq.~(24)]{FTZ},
\[
 P(u,v)\sim C_{\rm gap} e^{-3L/8},\qquad
 T(x)=\tanh x+\tanh(x/2),
\]
where the constant is given by
\[
 \log C_{\rm gap}=\tfrac14\log(\pi^2/2)-\tfrac\gamma2
 -\tfrac18\int_0^\infty \log x\, (T(x)^2)'\dd x.
\]
Dornic and Conte \cite[Appendix D, following (D40)]{DC} give the even
determinant constant with exponential factor $e^{-3\ell/16}$, so
the lengths match at $\ell=2L$. Their odd determinant has an extra
factor $\ell+6\log2$. Thus a logarithmic correction in one sector and
its absence in another already have a continuous counterpart.

For an explicit normalization check, put
$\eta(s)=(1-2^{1-s})\zeta(s)$ and
$L_4(s)=4^{-s}(\zeta(s,1/4)-\zeta(s,3/4))$.
Expanding in $q=e^{-x}$ gives
\[
 T(x)^2/4=1+\sum_{k\ge1}(-1)^k k(q^k+q^{2k})-\frac{q}{1+q^2}.
\]
Termwise integration after differentiation, initially for $\Re s>2$,
therefore gives
\[
 \int_0^\infty x^s(T(x)^2)'\dd x
 =4\Gamma(1+s)\big[(1+2^{-s})\eta(s-1)+L_4(s)\big].
\]
The left side is holomorphic for $\Re s>-2$. Differentiating at zero
and using the same Hurwitz values as above recovers the even constant
of \cite{DC} and gives the precise ratio
\begin{align*}
 C_{\rm gap}&=\frac{2^{23/24}\pi e^{3\zeta'(-1)}}{\Gamma(1/4)}
 =1.025017799788168630\ldots,\\
 \frac{C_0}{C_{\rm gap}}&=
 \frac{2^{-5/24}\sqrt\pi\,e^{(3/2)\zeta'(-1)}}{\Gamma(1/4)}
 =0.330154365404500352\ldots .
\end{align*}
These constants are attached to different limiting procedures.
The comparison uses the stated conventions for $n$ and $L$.
Matching exponents by setting $L=\log n$ does not identify the
finite-matrix probability with the power-series gap probability.

\section{Consequences}\label{applications}
\begin{corollary}
For every fixed pair of parameters in Theorem~\ref{main},
$D_n(\alpha,\beta)$ takes both signs infinitely often. Moreover
\[
 n^{-2\kappa}\big[D_n(1/2,\beta)^2+(\beta-1)D_n(3/2,\beta)^2\big]
 =A_{1/2}^2+O(n^{-1}).
\]
\end{corollary}
\begin{proof}
The phase increases without bound and its increments tend to zero.
It visits arcs on which the cosine exceeds $1/2$ and arcs on which
it is below $-1/2$ infinitely often. For $b=1$ the gamma ratio in
\eqref{dependence} is $1/(2ia)$, while $J_1=-f(0)/2$. Hence
$A_{3/2}=A_{1/2}/\sqrt{\beta-1}$ and
$\theta_{3/2}=\theta_{1/2}-\pi/2$ modulo $2\pi$. Apply \eqref{correction}
to each shift before squaring.
\end{proof}

\begin{corollary}
Let $M_{2n}$ be the upper left $2n\times2n$ block of a Haar orthogonal
matrix of size $2n+1$. Let $R_n$ count its real eigenvalues.
Use the constants of Theorem~\ref{main} at $\alpha=1/2$ and $\beta=2$.
Then, with $N=n-1/4$,
\begin{align*}
 &\mathbb P(R_n\equiv0\pmod4)-\mathbb P(R_n\equiv2\pmod4)\\
 &\hspace{12mm}=N^\kappa\left[A_{1/2}\cos(a\log N+\theta_{1/2})+O(N^{-2})\right].
\end{align*}
In particular, the more probable of the two residue classes switches
infinitely often.
\end{corollary}
\begin{proof}
By \cite[Proposition 1.2, (1.8)--(1.9)]{GP} at truncation parameter one,
the diagonal factor in (1.7) is the identity and the entries in
(1.8) are $1/[\pi(j+k+1/2)]$. Hence $\mathbb E e^{sR_n}=D_n(1/2,1-e^{2s})$ for $s\in\C$. The nonreal
eigenvalues occur in conjugate pairs, so $R_n$ is even. Take $s=i\pi/2$.
\end{proof}

\begin{corollary}
For fixed parameters as in Theorem~\ref{main} and fixed $B>0$,
\[
 \#\{1\le n\le T:\ |D_n(\alpha,\beta)|\le B N^{\kappa-1}\}
 =O_{\alpha,\beta,B}(\log(2T)).
\]
If $\alpha$ and $\beta$ are both algebraic, no $D_n$ vanishes.
\end{corollary}
\begin{proof}
On each dyadic interval $M\le N<2M$ the indicated inequality
forces $|\cos(a\log N+\theta_\alpha)|=O(M^{-1})$.
The phase spans an interval of length $a\log 2$ and its derivative
is at least $a/(2M)$. The admissible points lie in boundedly many
intervals of bounded length. Summing over dyadic intervals proves
the estimate. For algebraic parameters, $\det(I-z\beta H_{n,\alpha})$
is a polynomial with algebraic coefficients and constant term one.
It cannot vanish at the transcendental number $1/\pi$.
\end{proof}
For arbitrary real parameters isolated exact zeros are possible.
For instance $D_1(1,\pi)=0$. The counting bound leaves open whether
a fixed pair can yield infinitely many exact zeros.

\paragraph{Further question.}
Does the centered expansion extend to all even powers of $N^{-1}$
with oscillatory coefficients? Theorem~\ref{main} only eliminates the
first odd power.

\section{Numerical checks}
We evaluated \eqref{A}--\eqref{dependence} by numerical integration
without fitting and computed the determinants independently by LU
factorization. For each size we used $\beta\in\{2,10,50\}$ and
$\alpha\in\{0.5,0.501,0.75,1,1.2,1.5,2,3.7,8\}$.
The table reports maxima over the 27 pairs. Here
\[
 E_n(T)=\frac{|D_n(\alpha,\beta)-A_\alpha T^\kappa
 \cos(a\log T+\theta_\alpha)|}{A_\alpha n^\kappa}.
\]
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$&$\max E_n(n)$&$\max E_n(N)$&$\max n^2E_n(N)$\\
\midrule
125 &$2.479\cdot10^{-2}$&$1.588\cdot10^{-4}$&2.48\\
500 &$7.692\cdot10^{-3}$&$1.418\cdot10^{-5}$&3.55\\
2000&$2.723\cdot10^{-3}$&$1.213\cdot10^{-6}$&4.85\\
4000&$1.061\cdot10^{-3}$&$2.456\cdot10^{-7}$&3.93\\
\bottomrule
\end{tabular}
\end{center}
A separate check uses Cholesky pivots of the positive Gram matrix.
To form this matrix, write $h=g+C V$, $V=g/(x^2-a^2)$. Compute
$V_{00}$ by quadrature, then generate the first column and, by symmetry,
the first row. Generate the other rows from $(M_\alpha-CI)V=g$
using \eqref{jac}. The pivot at index $n$ gives $F_{n+1}/F_n$.
For $\alpha=1,\ \beta=2$ the scaled residual
$N^3(\log(F_{n+1}/F_n)-v_0\ell)$ at $n=256,512,1024,2048$ was
$-0.04460,-0.04473,-0.04480,-0.04483$, respectively.
The scripts check 147 pivots. For 21 parameter pairs we also compared
the $6\times6$ Gram matrix with independent numerical integration of
the terminating hypergeometric polynomials. The largest discrepancy,
measured in the entrywise maximum norm relative to the integrated
matrix, was $4.70\cdot10^{-14}$. All tests use floating-point
arithmetic and play no role in the proof. The constants use
\texttt{mpmath} at 42 decimal digits before conversion to binary64.
The LU and Cholesky factorizations use double precision. The Gram
recurrence uses NumPy's platform-dependent \texttt{longdouble}
with a double-precision quadrature seed. No interval bounds are claimed.

Below the threshold we compared the positive determinant constant
with the continued coefficient in Section~\ref{below} for
$d=0.2,0.4,2/3$ and $\alpha=0.5,1,3.7$. The largest relative difference
between the two quadratures was below $3\cdot10^{-23}$.
This measures internal agreement of the formulas. Finite determinants
at $n=128,512,2048$ are reported separately in the supplement.

At $\beta=1$ we evaluated the explicit terms in
\eqref{halfcrit}--\eqref{gencrit} and computed direct determinants
by Cholesky factorization for $\alpha=0.5,0.501,0.75,1,1.5,2.3,5$
and $n=128,512,2048$. At $n=2048$ the largest absolute relative
discrepancy was below $4.2\cdot10^{-8}$.

The script \texttt{constants.py} uses 60 decimal digits to compare the two
integrals in Sections 7.3 and 7.4 with the corresponding closed forms.
The first 40 significant digits agree in each case.

\paragraph{AI assistance.}
OpenAI's ChatGPT was used extensively to develop the arguments, draft
the manuscript, prepare the numerical checks and search the literature.

\clearpage
\noindent Theorem and equation numbers in the citations refer to the linked
preprint versions.\par

\end{document}